%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=27mm]{geometry}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\F}{\mathcal{F}}

\newcommand{\zone}{Z}

\title{Maker needs at least ten moves to build Snaky}
\author{Tonan Kamata\\ \small Graduate School of Science, Tohoku University\\ \small \href{mailto:tonankamata@gmail.com}{\texttt{tonankamata@gmail.com}}
\and Hironori Kiya\\ \small Osaka Metropolitan University}
\date{3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
In Harary's generalized tic-tac-toe, the three cells in a line are replaced by a given polyomino. We consider its Maker--Breaker version on the infinite square grid: two players, Maker and Breaker, alternately take cells, and Maker, who moves first, wants to own all cells of a translated, rotated or reflected copy of the polyomino, while Breaker only tries to prevent this. For the six-cell polyomino Snaky, Maker was recently shown to win within 21 moves of her own, and this number was then lowered to 14. We prove a bound in the other direction: Breaker can prevent Maker from completing Snaky with her first nine moves. The proof groups Maker's cells into clusters such that Breaker can answer in each cluster separately, and it combines clusters only when a move of Maker touches several of them. This reduces the infinite game to a finite list of cases with a prepared reply for each, which we verified by computer. The replies and the programs that check them are publicly available.
\end{abstract}

\section{Introduction}

In tic-tac-toe, two players alternately mark cells of a $3\times3$ board, and the first to own three cells in a line wins. The game has many generalizations of the following form: there are a board and a collection of \emph{winning sets} of cells, two players alternately take cells, and each wants to own all cells of a winning set. Hales and Jewett \cite{HJ} studied lines in higher-dimensional cubes. Another well-known case is $k$-in-a-row on the infinite square grid $\Z^2$, where the winning sets are the $k$ consecutive cells of a horizontal, vertical or diagonal line.

Harary proposed to replace the lines by an arbitrary shape \cite{Gardner,HararySkinny}. In \emph{Harary's generalized tic-tac-toe}, one fixes a polyomino $P$, that is, a finite edge-connected set of cells of $\Z^2$, and the winning sets are the \emph{copies} of $P$, its images under translations, rotations and reflections. As in tic-tac-toe, the first player to own a copy wins, and the game is a draw if this never happens \cite[Section~4]{Beck}.

In all these games the second player cannot have a winning strategy, because an additional cell never harms its owner and the first player could therefore adopt such a strategy herself. The best the second player can hope for is to prevent the first player from winning. One therefore often studies the \emph{Maker--Breaker} version, also called the weak game: the first player, \emph{Maker}, wins if at some point she owns all cells of a winning set, and the second player, \emph{Breaker}, wins if this never happens. A winning set owned by Breaker does not count. The original version is called the \emph{strong} game. If Breaker wins the Maker--Breaker version, then the strong game is a draw; for example, Breaker wins $k$-in-a-row on $\Z^2$ for every $k\ge 8$ \cite{Zetters}. The converse fails: on the $3\times3$ board of tic-tac-toe, Maker wins the Maker--Breaker version, whereas the strong game is a draw.

From now on we consider the Maker--Breaker version of Harary's game, unless we say otherwise. The first question is for which polyominoes Maker wins. For all polyominoes but twelve, Breaker wins by a simple strategy: he fixes in advance disjoint pairs of cells such that every copy of $P$ contains one of the pairs, and whenever Maker takes a cell of a pair, he takes the other one. For eleven of the remaining twelve, Maker was known to win; see \cite{HS} for this summary. The twelfth is \emph{Snaky}, the six-cell polyomino
\[
  S=\{(0,0),(1,0),(2,0),(3,0),(3,1),(4,1)\}
\]
in Figure~\ref{fig:snaky}.

For a long time it was open who wins the Maker--Breaker version for Snaky. Harborth and Seemann \cite{HaSe} showed that no pairing strategy as above works for Breaker. Halupczok and Schlage-Puchta \cite{HS} showed that Breaker wins on the $8\times8$ board, and that Maker wins on $\Z^2$ if she is given one additional cell at the start; for the latter see also \cite{IM}. They also showed that Maker wins on sufficiently large three-dimensional boards, after Sieben \cite{Sieben} had proved this in dimension 41. In September 2026 a preprint of OpenAI \cite{OpenAI} settled this question: Maker wins on $\Z^2$, and she needs at most 21 moves of her own. The preprint makes no claim about the strong game, and we do not know of a proof that decides the strong game for Snaky. Faster strategies for the Maker--Breaker version were found soon afterwards. The shortest one we know of, by Lipkinz \cite{Lipkinz}, needs at most 14 moves of Maker and comes with a proof in the proof assistant Lean.

Once Maker is known to win, the next question is how fast. We count only Maker's own moves. Let $m$ be the least number $k$ such that Maker, starting on the empty grid, has a strategy that completes a copy of $S$ with at most $k$ of her own moves against every play of Breaker. The strategies above give upper bounds for $m$. This paper gives a lower bound. We are not aware of an earlier published one.

\begin{theorem}\label{thm:main}
On the empty grid $\Z^2$ with Maker moving first, Breaker has a strategy under which Maker owns no copy of $S$ after her first nine moves.
\end{theorem}

In other words, $m\ge 10$. The theorem also applies to the strong game: if the second player follows Breaker's strategy, then the first player owns no copy of $S$ after her first nine moves.

The proof is computer-assisted: it consists of a reduction, proved in Sections~\ref{sec:reduction} and~\ref{sec:five}, and a finite verification, described in Section~\ref{sec:comp}. Together with the upper bound of \cite{Lipkinz}, which we have not checked ourselves, Theorem~\ref{thm:main} gives $10\le m\le 14$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.5]
\foreach \x/\y in {0/0,1/0,2/0,3/0,3/1,4/1} \draw[thick,fill=black!20] (\x,\y) rectangle ++(1,1);
\end{tikzpicture}
\hspace{18mm}
\input{zone.tex}
\caption{Left: the polyomino Snaky. Right: a cell of Maker (black disc) with Breaker's reply on its left (white disc). This is the reply used in the proof when Maker plays far from her earlier cells. The dark cells are the other cells of the copies of $S$ that contain Maker's cell and avoid Breaker's. The dark and light cells together are 166 cells. If Maker takes a second cell outside them, then no copy through it that avoids the white disc shares a cell with a copy through the first one.}
\label{fig:snaky}
\end{figure}

\paragraph{Idea of the proof.}
The difficulty is that Maker may play arbitrarily far from her earlier cells, so there are infinitely many positions to consider. Distant cells should not help her soon, however. We make this precise by dividing Maker's cells into clusters. We call two clusters separated if no copy of $S$ that Maker can still complete through one of them shares a cell with such a copy through the other. A move touches a cluster if it is not separated from it in this sense. When a move touches no cluster, Breaker replies next to it, as in Figure~\ref{fig:snaky}. When it touches one or more clusters, Breaker has a prepared reply that depends only on these clusters, and after it their union together with the new cell is again divided into separated clusters. Within nine moves only clusters with few cells occur in this way, and up to symmetry there are finitely many cases. When only five moves of Maker remain, every copy she can still complete contains one of her present cells, so what remains is a game on finitely many finite sets.

\section{Positions, zones and clusters}\label{sec:def}

A \emph{copy} is an image of $S$ under a map $x\mapsto gx+t$, where $g$ is one of the eight symmetries of the square fixing the origin and $t\in\Z^2$. Each cell lies in exactly 48 copies.

A \emph{position} $(M,W,n)$ consists of disjoint finite sets $M,W\subset\Z^2$, the cells of Maker and of Breaker, and an integer $n\ge 0$, the number of moves Maker still has. It is Maker's turn. The position is \emph{safe} if Breaker has a strategy under which Maker, making at most $n$ further moves, does not own all cells of a copy at any time, including the start. Theorem~\ref{thm:main} says that $(\emptyset,\emptyset,9)$ is safe. An additional cell never harms the player who owns it. We use this in two ways: safety is preserved when $W$ grows, when $M$ shrinks and when $n$ decreases; and whenever a strategy asks Breaker for a cell that he already owns, he may take any empty cell instead.

\begin{definition}
Let $X$ and $V$ be finite subsets of $\Z^2$. The \emph{zone} $\zone(X,V)$ is the union of all copies that meet $X$ and are disjoint from $V$. Two sets $X,Y$ are \emph{separated under} $V$ if $\zone(X,V)\cap\zone(Y,V)=\emptyset$. A cell $c$ \emph{touches} $X$ \emph{under} $V$ if $\zone(\{c\},V)\cap\zone(X,V)\ne\emptyset$.
\end{definition}

If $V\subseteq V'$, then $\zone(X,V')\subseteq\zone(X,V)$. Thus separation under $V$ implies separation under $V'$.

When Maker has only few moves left, what matters about a cluster $A$ is which cells she still needs for the copies through it. For finite sets $A,V$ and $n\ge 0$, put
\[
  \F(A,V,n)=\{C\setminus A : C\text{ a copy},\ C\cap A\ne\emptyset,\ C\cap V=\emptyset,\ |C\setminus A|\le n\}.
\]
This is a finite family of finite sets. A finite family $\F$ of finite subsets of $\Z^2$ is called \emph{$n$-safe} if in the game where Maker moves first, both players alternately take cells not taken before, and Maker makes at most $n$ moves, Breaker can prevent Maker from owning, at the start or later, all cells of a member of $\F$. In particular, an $n$-safe family does not contain the empty set. Subfamilies of $n$-safe families are $n$-safe.

A \emph{state} is a pair $(A,V)$ of disjoint finite subsets of $\Z^2$ with $A\neq\emptyset$. We think of $A$ as a cluster of Maker's cells and of $V$ as cells that are unavailable to copies through $A$. The cells of $V$ need not all belong to Breaker; some may belong to Maker, in other clusters. Below, $\T$ will be a set of states for which Breaker has prepared replies, and we want to describe the positions that split into separated clusters from $\T$.

\begin{definition}\label{def:clustered}
Let $\T$ be a set of states. A position $(M,W,n)$ is \emph{clustered over} $\T$ if there are a partition $M=M_1\sqcup\dots\sqcup M_s$ and states $(M_i,V_i)\in\T$ such that
\begin{enumerate}
\item[(P1)] $V_i\subseteq W\cup M$ for every $i$;
\item[(P2)] $M_i$ and $M_j$ are separated under $W$ for all $i\ne j$.
\end{enumerate}
\end{definition}

The prepared replies refer to $V_i$, whereas the game is played with Breaker's cells $W$. The next lemma lets us pass from $W$ to $V_i$.

\begin{lemma}\label{lem:zone}
In the situation of Definition~\ref{def:clustered}, let $C$ be a copy with $C\cap W=\emptyset$ and $C\cap M_i\ne\emptyset$. Then $C\cap M_j=\emptyset$ for all $j\neq i$, and $C\cap V_i=\emptyset$. Moreover, if a cell $c\notin M\cup W$ touches $M_i$ under $W$, then $c$ touches $M_i$ under $V_i$.
\end{lemma}

\begin{proof}
If $C$ met $M_j$ with $j\ne i$, then $C$ would lie in both $\zone(M_i,W)$ and $\zone(M_j,W)$, contradicting (P2). Since $V_i$ is disjoint from $M_i$, (P1) gives $V_i\subseteq W\cup\bigcup_{j\ne i}M_j$, so $C\cap V_i=\emptyset$.

For the second claim, let $C_1\ni c$ and $C_2$ be copies disjoint from $W$ that share a cell, with $C_2\cap M_i\ne\emptyset$. By the first claim, $C_2$ is disjoint from $V_i$. If $C_1$ contained a cell of $M_j$ with $j\ne i$, then the common cell of $C_1$ and $C_2$ would lie in $\zone(M_j,W)\cap\zone(M_i,W)$, contradicting (P2). So $C_1$ is disjoint from $W\cup\bigcup_{j\neq i}M_j\supseteq V_i$.
\end{proof}

\section{Reduction to a finite table}\label{sec:reduction}

Let $r=(-1,0)$. When Maker plays a cell $c$ that touches no cluster, Breaker will reply $c+r$. When $c$ touches the clusters $K_1,\dots,K_t$ and no others, Breaker will play a prepared reply $\rho$. The following definition lists what we require of these replies: after $\rho$, the set $K=K_1\cup\dots\cup K_t\cup\{c\}$ must again split into separated clusters for which replies are prepared. In condition (T3), the set $W^*$ plays the role of Breaker's actual cells. Its existence is necessary for the case to arise in a game, and it leaves only finitely many cases up to translation. The numbers in it come from the fact that, in the game of Theorem~\ref{thm:main}, a position with $n$ moves left for Maker has $|M|=|W|=9-n$.

\begin{definition}\label{def:table}
A \emph{table} is a sequence $\T_8\subseteq\T_7\subseteq\T_6\subseteq\T_5$ of sets of states satisfying the following three conditions.
\begin{enumerate}
\item[(T1)] For every $(A,V)\in\T_5$, the family $\F(A,V,5)$ is $5$-safe.
\item[(T2)] $(\{c\},\{c+r\})\in\T_8$ for every $c\in\Z^2$.
\item[(T3)] Let $n\in\{6,7,8\}$, let $(K_1,V_1),\dots,(K_t,V_t)\in\T_n$ with $t\ge1$, and put $L=\bigcup_iK_i$ and $B=\bigcup_iV_i$. Let $c\notin L\cup B$ be a cell. Suppose that the $K_i$ are pairwise disjoint, that $|L|\le 9-n$, that $c$ touches $K_i$ under $V_i$ for every $i$, and that there is a set $W^*\subset\Z^2$ with
\begin{itemize}
\item $|W^*|\le 9-n$, \ $W^*\cap(L\cup\{c\})=\emptyset$, \ $|(B\setminus L)\setminus W^*|\le 9-n-|L|$;
\item $c$ touches every $K_i$ under $W^*$, and the $K_i$ are pairwise separated under $W^*$.
\end{itemize}
Put $K=L\cup\{c\}$ and $V=B\setminus K$. Then there are a cell $\rho\notin K$, a partition $K=L_1\sqcup\dots\sqcup L_q$ and states $(L_a,U_a)\in\T_{n-1}$ such that
\begin{itemize}
\item $U_a\subseteq V\cup\{\rho\}\cup(K\setminus L_a)$ for every $a$;
\item $L_a$ and $L_b$ are separated under $V\cup\{\rho\}$ for all $a\neq b$.
\end{itemize}
\end{enumerate}
\end{definition}

\begin{theorem}\label{thm:table}
If a table exists, then $(\emptyset,\emptyset,9)$ is safe.
\end{theorem}

\begin{proof}
We show by induction on $n$ that for $5\le n\le 8$ every position $(M,W,n)$ with $|M|\le 9-n$ and $|W|\le 9-n$ that is clustered over $\T_n$ is safe. This suffices: when Maker takes a first cell $c$, Breaker replies $c+r$, and the resulting position $(\{c\},\{c+r\},8)$ is clustered over $\T_8$ by (T2).

\emph{Case $n=5$.} Let $M=M_1\sqcup\dots\sqcup M_s$ with states $(M_i,V_i)\in\T_5$ be as in Definition~\ref{def:clustered}. Since $|S|=6$, a copy that Maker completes with at most five more moves meets $M$, and it is disjoint from $W$. By Lemma~\ref{lem:zone} it meets exactly one $M_i$ and is disjoint from $V_i$. Hence the cells Maker still needs for it form a member of $\F_i:=\F(M_i,V_i,5)$ that arises from a copy disjoint from $W$. Let $\F_i'\subseteq\F_i$ consist of the members arising in this way. By (T1), each $\F_i'$ is $5$-safe. Members of $\F_i'$ lie in $\zone(M_i,W)$, so by (P2) the members of $\F_i'$ and $\F_j'$ are disjoint for $i\ne j$. Breaker therefore answers each move of Maker inside the union of $\F_i'$ according to a strategy for $\F_i'$, and moves elsewhere arbitrarily. No member of any $\F'_i$ is ever completed.

\emph{Case $n\ge 6$.} Let $(M,W,n)$ be clustered over $\T_n$ with parts $(M_i,V_i)$, and let Maker take the cell $c\notin M\cup W$. Let $I$ be the set of indices $i$ for which $c$ touches $M_i$ under $W$. Put $L=\bigcup_{i\in I}M_i$, $K=L\cup\{c\}$ and $V=\bigl(\bigcup_{i\in I}V_i\bigr)\setminus K$.

We first define $\rho$ and a division of $K$ as in the conclusion of (T3). If $I=\emptyset$, take $\rho=c+r$, the single part $L_1=\{c\}$ and $U_1=\{c+r\}$; here $V=\emptyset$. If $I\neq\emptyset$, we apply (T3) to the states $(M_i,V_i)$, $i\in I$, with $W^*=W$. The hypotheses hold: $c\notin V_i$ because $V_i\subseteq W\cup M$; $c$ touches $M_i$ under $V_i$ by Lemma~\ref{lem:zone}; and with $B=\bigcup_{i\in I}V_i$ we have $(B\setminus L)\setminus W\subseteq M\setminus L$, which has at most $9-n-|L|$ elements. The remaining hypotheses are immediate. Breaker takes $\rho$ if it is empty and an arbitrary empty cell otherwise. Let $M'=M\cup\{c\}$, and let $W'$ be the set of Breaker's cells after this reply. As $\rho\notin K$,
\begin{equation}\label{eq:rho}
  \rho\in W'\cup(M\setminus K),\qquad V\subseteq W\cup (M\setminus K).
\end{equation}

We claim that $(M',W',n-1)$ is clustered over $\T_{n-1}$ by the states $(L_a,U_a)$ and the states $(M_k,V_k)$ with $k\notin I$. The latter belong to $\T_{n-1}$ because $\T_n\subseteq\T_{n-1}$. Both (P1) and (P2) will follow from the next statement.

\smallskip
($\ast$) \emph{A copy $C$ with $C\cap W'=\emptyset$ and $C\cap K\neq\emptyset$ is disjoint from $M\setminus K$ and from $V\cup\{\rho\}$.}
\smallskip

\noindent Suppose that $C$ contains a cell of $M_k$ with $k\notin I$. If $C$ meets $M_i$ for some $i\in I$, this contradicts (P2). Otherwise $c\in C$, and then $C\subseteq\zone(\{c\},W)\cap\zone(M_k,W)$, so $c$ touches $M_k$ under $W$, contradicting $k\notin I$. Hence $C\cap(M\setminus K)=\emptyset$, and \eqref{eq:rho} gives the rest.

For (P1), $U_a\subseteq V\cup\{\rho\}\cup(K\setminus L_a)\subseteq W'\cup M'$ by \eqref{eq:rho}, and $V_k\subseteq W\cup M\subseteq W'\cup M'$. For (P2) there are three kinds of pairs. By ($\ast$), $\zone(L_a,W')\subseteq\zone(L_a,V\cup\{\rho\})$, so $L_a$ and $L_b$ are separated under $W'$ for $a\ne b$. The sets $M_k$ and $M_l$ with $k\neq l$, both outside $I$, are separated under $W\subseteq W'$. Finally, suppose that copies $C$ and $D$ disjoint from $W'$ share a cell, with $C\cap L_a\ne\emptyset$ and $D\cap M_k\neq\emptyset$ for some $k\notin I$. If $C$ meets $M_i$ for some $i\in I$, this contradicts (P2). Otherwise $c\in C$, and then $c$ touches $M_k$ under $W$, contradicting $k\notin I$. This proves the claim.

Since $|M'|\le 9-(n-1)$ and $|W'|\leq 9-(n-1)$, the position $(M',W',n-1)$ is safe by induction. In particular $M'$ contains no copy. As $c$ was arbitrary, $(M,W,n)$ is safe.
\end{proof}

\section{Deciding whether a family is 5-safe}\label{sec:five}

Condition (T1) asks whether certain finite families are $5$-safe. A direct game search is expensive, because Maker has many moves and Breaker has many replies. The following criterion, which holds for every $n$, reduces the question to small connected families. Call a finite family \emph{connected} if it cannot be written as the union of two nonempty subfamilies such that every member of one is disjoint from every member of the other. Every finite family of nonempty sets is the union of its connected components.

\begin{lemma}\label{lem:components}
A finite family of nonempty sets is $n$-safe if and only if each of its connected components is $n$-safe.
\end{lemma}

\begin{proof}
A component is a subfamily, which gives one direction. For the other, Breaker answers a move in the union of a component by a strategy for that component. Moves outside all components are irrelevant.
\end{proof}

Let $\F$ be a finite family of nonempty sets, let $n\ge1$ and let $c$ be a cell in the union of $\F$. After Maker takes $c$, the sets she still has to complete, and can complete with $n-1$ moves, form the family
\[
  \F_c=\{A\setminus\{c\}:A\in\F,\ |A\setminus\{c\}|\le n-1\}.
\]
If $\emptyset\in\F_c$, Maker has won. Otherwise we give each component $\mathcal G$ of $\F_c$ the value
\begin{itemize}
\item $0$ if $\mathcal G$ is $(n-1)$-safe;
\item $1$ if $\mathcal G$ is not $(n-1)$-safe, but $\{A\in\mathcal G:\rho\notin A\}$ is $(n-1)$-safe for some cell $\rho$;
\item $2$ otherwise.
\end{itemize}

\begin{proposition}\label{prop:rule}
Let $n\ge 1$. A finite family $\F$ of nonempty sets is $n$-safe if and only if, for every cell $c$ in the union of $\F$, we have $\emptyset\notin\F_c$, no component of $\F_c$ has value $2$, and at most one component of $\F_c$ has value $1$.
\end{proposition}

\begin{proof}
Taking a cell outside the union of $\F$ is never better for Maker than taking one inside, so it suffices to consider moves $c$ in the union. After such a move Breaker needs a reply $\rho$ such that $\{A\in\F_c:\rho\notin A\}$ is $(n-1)$-safe. The reply changes at most one component of $\F_c$. By Lemma~\ref{lem:components}, all other components must have value $0$, and the changed one must have value at most $1$. Conversely, if the stated condition holds, Breaker replies in the component of value $1$ if there is one, and arbitrarily otherwise.
\end{proof}

Every finite family of nonempty sets is $0$-safe. For $n=1$ the criterion says that $\F$ has no member with one element, and for $n=2$ that in addition its members with two elements are pairwise disjoint. For larger $n$ we apply it recursively. The value of a component does not change under translations, rotations and reflections, so each component needs to be treated only once up to these symmetries.

\section{The table and its verification}\label{sec:comp}

\begin{proposition}[computer-assisted]\label{prop:table}
A table in the sense of Definition~\ref{def:table} exists.
\end{proposition}

Theorem~\ref{thm:main} follows from Theorem~\ref{thm:table} and Proposition~\ref{prop:table}.

\paragraph{The states.}
Let $\sigma$ be the reflection $(x,y)\mapsto(x,-y)$, which fixes $r$. All sets of states below are closed under translations and under $\sigma$. A class of states means a class under these symmetries.
\begin{itemize}
\item $\T_8$ consists of the states $(\{c\},\{c+r\})$.
\item $\T_7$ contains in addition states with two cells of Maker. There are 166 cells $u$ that touch $\{0\}$ under $\{r\}$, other than $0$ and $r$ (Figure~\ref{fig:snaky}). They form 90 orbits under $\sigma$. For one cell $u$ of each orbit the file gives a reply $r_2(u)$, and we put $r_2(\sigma u)=\sigma r_2(u)$ if $\sigma u\ne u$. The states are $(\{0,u\},\{r,r_2(u)\})$ and their images under $\sigma$. They form 66 classes, because exchanging the two cells of Maker can give the same state up to translation.
\item $\T_6$ contains in addition 8{,}945 classes of states with three cells of Maker.
\item $\T_5$ consists of all states $(A,V)$ for which $\F(A,V,5)$ is $5$-safe.
\end{itemize}

\paragraph{The cases of (T3).}
Since every cluster is touched by $c$, translating $c$ to the origin leaves finitely many cases. The bound $|L|\le 9-n$ shows which clusters can occur together. For $n=8$ the only case is a single cluster with one cell, and the reply is the one that defines $\T_7$; this case recurs for $n=7$ and $n=6$ with the same reply. For the remaining cases the following table gives the number of cells in the clusters and the number of cases the program treats.
\begin{center}
\begin{tabular}{llr}
\toprule
$n$ & sizes of $K_1,\dots,K_t$ & cases\\
\midrule
7 & $2$ & 13{,}955\\
7 & $1,1$ & 3{,}135\\
6 & $2$ & 13{,}955\\
6 & $1,1$ & 6{,}193\\
6 & $2,1$ & 906{,}005\\
6 & $1,1,1$ & 31{,}122\\
6 & $3$ & 2{,}583{,}915\\
\bottomrule
\end{tabular}
\end{center}
These cases suffice. For the clusters with two cells the program uses the states \[(\{0,u\},\{r,r_2(u)\})\] and their translates only. Their images under $\sigma$ are missing from this list when $\sigma u=u$ but $\sigma r_2(u)\neq r_2(u)$. Since $|L|\le 3$, at most one cluster has two cells, and then the others have one cell each. So every case that contains such an image is the image under $\sigma$ of a case treated by the program. The conclusion of (T3) carries over, because the sets $\T_n$ are closed under $\sigma$. In the last row we take one state from each class and all cells $c$. In the other rows, cases that differ by $\sigma$ are counted once.

For each case with $n=7$ we give $\rho$ and, where needed, a partition of $K$ into states of $\T_6$. For $n=6$ we give only $\rho$, and the partition has the single part $K$. The condition is then that $(K,V\cup\{\rho\})$ belongs to $\T_5$, that is, that $\F(K,V\cup\{\rho\},5)$ is $5$-safe.

\paragraph{The families of (T1).}
Thus the following families have to be $5$-safe: those of the states in $\T_6$, given by one state with one cell, one state for each of the 90 orbits and one for each of the $8{,}945$ classes, and one for each of the $13{,}955+6{,}193+906{,}005+31{,}122+2{,}583{,}915$ cases with $n=6$. These are $3{,}550{,}226$ families, some of which coincide up to symmetry.

\paragraph{The programs.}
The repository \url{https://github.com/TonanKamata/snaky-lower-bound} contains the replies and partitions (\texttt{cert.txt.xz}) and two C++ programs that check them and use only the standard library. Version 1.0.0 is archived at \url{https://doi.org/10.5281/zenodo.25917159}.
\begin{itemize}
\item \texttt{independent\_steps} enumerates all cases of (T3) from the definition, checks that the file has an entry for each of them and that the entry satisfies the conclusion of (T3) for $n=7$ and $n=8$, and writes out the list of all families that have to be $5$-safe. To decide whether a set $W^*$ exists, it first chooses at most $9-n-|L|$ cells of $B\setminus L$ that are left out, puts the other cells of $B\setminus L$ into $W^*$, and then enlarges $W^*$ step by step. As long as two of the clusters are not separated under the cells chosen so far, there are two copies that show this, and the program branches over the cells of these copies, one of which must be added. The program found no missing case and no violation. It takes a few minutes.
\item \texttt{local\_rule} decides $5$-safety of all these families by Proposition~\ref{prop:rule}. Before it considers the moves in $\F$, it checks that the members of $\F$ with at most $n-1$ cells form an $(n-1)$-safe family, which is necessary. After a move $c$ it then examines only the components of $\F_c$ that contain a set $A\setminus\{c\}$ with $c\in A\in\F$, since the others have value $0$. All of the families are $5$-safe. In the course of this the program met $1{,}490{,}896$ different connected families whose $5$-safety had to be decided. Maker's moves in them led to $1{,}076{,}589$ different components. With $n=5$ in the definition of the value, $3{,}535$ of these have value $1$ and none has value $2$. The run took 8 minutes on a laptop with four threads.
\end{itemize}

\paragraph{Tests of the programs.}
We also ran the programs on inputs where the answer should be negative. The program \texttt{independent\_steps} reported a failure when the entry for a single case was removed, when one reply was placed on a cell of Maker, and when one of the replies $r_2(u)$ or one of the replies for $n=7$ was replaced by a distant cell. The same happened when the program was made to ignore separation, or to allow $W^*$ one more cell, since then cases appear that the file does not cover. We compared \texttt{local\_rule} with a plain game search on small families, including more than $30{,}000$ that are not safe, and the answers agreed in all cases. When we removed cells from the sets $V$, \texttt{local\_rule} reported families that are not $5$-safe.

\paragraph{What the verification relies on.}
The verification relies on the correctness of the two programs and of the compiler, and on the absence of hash collisions: \texttt{local\_rule} recognises families it has met before by a 128-bit hash value and not by comparing them cell by cell. A collision could in principle lead to a wrong answer. With the number of families occurring here, a collision is extremely unlikely if the hash behaves like a random function, but we have not excluded it rigorously.

\section*{Use of AI systems}
This work was carried out with substantial use of AI systems, under the direction of the authors. We used the following models.
\begin{itemize}
\item Claude Opus 5.5 (Anthropic): finding and proving the reduction to a finite table, writing the program that generated the table, and a first check of the table.
\item Claude Opus 5.6 (Anthropic): writing the programs that check the table again with separate code, running them, collecting the references, and drafting and revising the text of this paper.
\item Claude Fable 5.1 (Anthropic), Claude Opus 5.5 and GPT-6 Astra (OpenAI): search programs, checking programs and proofs for the weaker bounds $m\ge 7$, $m\ge 8$ and $m\ge 9$, which preceded this work and are not used in the proof given here.
\item Claude Fable 5.2 (Anthropic): comments on a draft of this paper.
\end{itemize}
The authors revised the text and checked the proofs. The authors take responsibility for the content.

\end{document}

%% file: zone.tex
\begin{tikzpicture}[scale=0.34]
\fill[black!12] (-7,-2) rectangle ++(1,1);
\fill[black!12] (-7,0) rectangle ++(1,1);
\fill[black!12] (-7,2) rectangle ++(1,1);
\fill[black!12] (-6,-2) rectangle ++(1,1);
\fill[black!12] (-6,-1) rectangle ++(1,1);
\fill[black!12] (-6,0) rectangle ++(1,1);
\fill[black!12] (-6,1) rectangle ++(1,1);
\fill[black!12] (-6,2) rectangle ++(1,1);
\fill[black!12] (-5,-5) rectangle ++(1,1);
\fill[black!12] (-5,-4) rectangle ++(1,1);
\fill[black!12] (-5,-3) rectangle ++(1,1);
\fill[black!12] (-5,-2) rectangle ++(1,1);
\fill[black!12] (-5,-1) rectangle ++(1,1);
\fill[black!12] (-5,0) rectangle ++(1,1);
\fill[black!12] (-5,1) rectangle ++(1,1);
\fill[black!12] (-5,2) rectangle ++(1,1);
\fill[black!12] (-5,3) rectangle ++(1,1);
\fill[black!12] (-5,4) rectangle ++(1,1);
\fill[black!12] (-5,5) rectangle ++(1,1);
\fill[black!12] (-4,-5) rectangle ++(1,1);
\fill[black!12] (-4,-4) rectangle ++(1,1);
\fill[black!12] (-4,-3) rectangle ++(1,1);
\fill[black!12] (-4,-2) rectangle ++(1,1);
\fill[black!12] (-4,-1) rectangle ++(1,1);
\fill[black!12] (-4,0) rectangle ++(1,1);
\fill[black!12] (-4,1) rectangle ++(1,1);
\fill[black!12] (-4,2) rectangle ++(1,1);
\fill[black!12] (-4,3) rectangle ++(1,1);
\fill[black!12] (-4,4) rectangle ++(1,1);
\fill[black!12] (-4,5) rectangle ++(1,1);
\fill[black!12] (-3,-5) rectangle ++(1,1);
\fill[black!12] (-3,-4) rectangle ++(1,1);
\fill[black!12] (-3,-3) rectangle ++(1,1);
\fill[black!12] (-3,-2) rectangle ++(1,1);
\fill[black!12] (-3,0) rectangle ++(1,1);
\fill[black!12] (-3,2) rectangle ++(1,1);
\fill[black!12] (-3,3) rectangle ++(1,1);
\fill[black!12] (-3,4) rectangle ++(1,1);
\fill[black!12] (-3,5) rectangle ++(1,1);
\fill[black!12] (-2,-8) rectangle ++(1,1);
\fill[black!12] (-2,-7) rectangle ++(1,1);
\fill[black!12] (-2,-6) rectangle ++(1,1);
\fill[black!12] (-2,-5) rectangle ++(1,1);
\fill[black!12] (-2,-4) rectangle ++(1,1);
\fill[black!12] (-2,-3) rectangle ++(1,1);
\fill[black!12] (-2,-2) rectangle ++(1,1);
\fill[black!12] (-2,0) rectangle ++(1,1);
\fill[black!12] (-2,2) rectangle ++(1,1);
\fill[black!12] (-2,3) rectangle ++(1,1);
\fill[black!12] (-2,4) rectangle ++(1,1);
\fill[black!12] (-2,5) rectangle ++(1,1);
\fill[black!12] (-2,6) rectangle ++(1,1);
\fill[black!12] (-2,7) rectangle ++(1,1);
\fill[black!12] (-2,8) rectangle ++(1,1);
\fill[black!12] (-1,-7) rectangle ++(1,1);
\fill[black!12] (-1,-6) rectangle ++(1,1);
\fill[black!12] (-1,-5) rectangle ++(1,1);
\fill[black!12] (-1,5) rectangle ++(1,1);
\fill[black!12] (-1,6) rectangle ++(1,1);
\fill[black!12] (-1,7) rectangle ++(1,1);
\fill[black!12] (0,-8) rectangle ++(1,1);
\fill[black!12] (0,-7) rectangle ++(1,1);
\fill[black!12] (0,-6) rectangle ++(1,1);
\fill[black!12] (0,-5) rectangle ++(1,1);
\fill[black!12] (0,-4) rectangle ++(1,1);
\fill[black!12] (0,4) rectangle ++(1,1);
\fill[black!12] (0,5) rectangle ++(1,1);
\fill[black!12] (0,6) rectangle ++(1,1);
\fill[black!12] (0,7) rectangle ++(1,1);
\fill[black!12] (0,8) rectangle ++(1,1);
\fill[black!12] (1,-7) rectangle ++(1,1);
\fill[black!12] (1,-6) rectangle ++(1,1);
\fill[black!12] (1,-5) rectangle ++(1,1);
\fill[black!12] (1,5) rectangle ++(1,1);
\fill[black!12] (1,6) rectangle ++(1,1);
\fill[black!12] (1,7) rectangle ++(1,1);
\fill[black!12] (2,-8) rectangle ++(1,1);
\fill[black!12] (2,-7) rectangle ++(1,1);
\fill[black!12] (2,-6) rectangle ++(1,1);
\fill[black!12] (2,-5) rectangle ++(1,1);
\fill[black!12] (2,-4) rectangle ++(1,1);
\fill[black!12] (2,-3) rectangle ++(1,1);
\fill[black!12] (2,-2) rectangle ++(1,1);
\fill[black!12] (2,2) rectangle ++(1,1);
\fill[black!12] (2,3) rectangle ++(1,1);
\fill[black!12] (2,4) rectangle ++(1,1);
\fill[black!12] (2,5) rectangle ++(1,1);
\fill[black!12] (2,6) rectangle ++(1,1);
\fill[black!12] (2,7) rectangle ++(1,1);
\fill[black!12] (2,8) rectangle ++(1,1);
\fill[black!12] (3,-5) rectangle ++(1,1);
\fill[black!12] (3,-4) rectangle ++(1,1);
\fill[black!12] (3,-3) rectangle ++(1,1);
\fill[black!12] (3,-2) rectangle ++(1,1);
\fill[black!12] (3,2) rectangle ++(1,1);
\fill[black!12] (3,3) rectangle ++(1,1);
\fill[black!12] (3,4) rectangle ++(1,1);
\fill[black!12] (3,5) rectangle ++(1,1);
\fill[black!12] (4,-5) rectangle ++(1,1);
\fill[black!12] (4,-4) rectangle ++(1,1);
\fill[black!12] (4,-3) rectangle ++(1,1);
\fill[black!12] (4,-2) rectangle ++(1,1);
\fill[black!12] (4,0) rectangle ++(1,1);
\fill[black!12] (4,2) rectangle ++(1,1);
\fill[black!12] (4,3) rectangle ++(1,1);
\fill[black!12] (4,4) rectangle ++(1,1);
\fill[black!12] (4,5) rectangle ++(1,1);
\fill[black!12] (5,-5) rectangle ++(1,1);
\fill[black!12] (5,-4) rectangle ++(1,1);
\fill[black!12] (5,-3) rectangle ++(1,1);
\fill[black!12] (5,-2) rectangle ++(1,1);
\fill[black!12] (5,-1) rectangle ++(1,1);
\fill[black!12] (5,0) rectangle ++(1,1);
\fill[black!12] (5,1) rectangle ++(1,1);
\fill[black!12] (5,2) rectangle ++(1,1);
\fill[black!12] (5,3) rectangle ++(1,1);
\fill[black!12] (5,4) rectangle ++(1,1);
\fill[black!12] (5,5) rectangle ++(1,1);
\fill[black!12] (6,-2) rectangle ++(1,1);
\fill[black!12] (6,-1) rectangle ++(1,1);
\fill[black!12] (6,0) rectangle ++(1,1);
\fill[black!12] (6,1) rectangle ++(1,1);
\fill[black!12] (6,2) rectangle ++(1,1);
\fill[black!12] (7,-2) rectangle ++(1,1);
\fill[black!12] (7,-1) rectangle ++(1,1);
\fill[black!12] (7,0) rectangle ++(1,1);
\fill[black!12] (7,1) rectangle ++(1,1);
\fill[black!12] (7,2) rectangle ++(1,1);
\fill[black!12] (8,-2) rectangle ++(1,1);
\fill[black!12] (8,0) rectangle ++(1,1);
\fill[black!12] (8,2) rectangle ++(1,1);
\fill[black!35] (-3,-1) rectangle ++(1,1);
\fill[black!35] (-3,1) rectangle ++(1,1);
\fill[black!35] (-2,-1) rectangle ++(1,1);
\fill[black!35] (-2,1) rectangle ++(1,1);
\fill[black!35] (-1,-4) rectangle ++(1,1);
\fill[black!35] (-1,-3) rectangle ++(1,1);
\fill[black!35] (-1,-2) rectangle ++(1,1);
\fill[black!35] (-1,-1) rectangle ++(1,1);
\fill[black!35] (-1,1) rectangle ++(1,1);
\fill[black!35] (-1,2) rectangle ++(1,1);
\fill[black!35] (-1,3) rectangle ++(1,1);
\fill[black!35] (-1,4) rectangle ++(1,1);
\fill[black!35] (0,-3) rectangle ++(1,1);
\fill[black!35] (0,-2) rectangle ++(1,1);
\fill[black!35] (0,-1) rectangle ++(1,1);
\fill[black!35] (0,1) rectangle ++(1,1);
\fill[black!35] (0,2) rectangle ++(1,1);
\fill[black!35] (0,3) rectangle ++(1,1);
\fill[black!35] (1,-4) rectangle ++(1,1);
\fill[black!35] (1,-3) rectangle ++(1,1);
\fill[black!35] (1,-2) rectangle ++(1,1);
\fill[black!35] (1,-1) rectangle ++(1,1);
\fill[black!35] (1,0) rectangle ++(1,1);
\fill[black!35] (1,1) rectangle ++(1,1);
\fill[black!35] (1,2) rectangle ++(1,1);
\fill[black!35] (1,3) rectangle ++(1,1);
\fill[black!35] (1,4) rectangle ++(1,1);
\fill[black!35] (2,-1) rectangle ++(1,1);
\fill[black!35] (2,0) rectangle ++(1,1);
\fill[black!35] (2,1) rectangle ++(1,1);
\fill[black!35] (3,-1) rectangle ++(1,1);
\fill[black!35] (3,0) rectangle ++(1,1);
\fill[black!35] (3,1) rectangle ++(1,1);
\fill[black!35] (4,-1) rectangle ++(1,1);
\fill[black!35] (4,1) rectangle ++(1,1);
\draw[gray!70,very thin] (-7,-8) grid (9,9);
\fill (0.5,0.5) circle (0.36);
\draw[thick,fill=white] (-0.5,0.5) circle (0.36);
\end{tikzpicture}

%% file: main.bbl
\begin{thebibliography}{99}
\raggedright
\bibitem{Beck} J. Beck, \emph{Combinatorial Games: Tic-Tac-Toe Theory}, Cambridge University Press, 2008.
\bibitem{Gardner} M. Gardner, Mathematical games: In which players of ticktacktoe are taught to hunt bigger game, \emph{Scientific American} \textbf{240} (1979), no.~4, 18--28.
\bibitem{HJ} A. W. Hales and R. I. Jewett, Regularity and positional games, \emph{Trans. Amer. Math. Soc.} \textbf{106} (1963), 222--229.
\bibitem{HS} I. Halupczok and J.-C. Schlage-Puchta, Achieving Snaky, \emph{Integers} \textbf{7} (2007), \#G2.
\bibitem{HararySkinny} F. Harary, Achieving the Skinny animal, \emph{Eureka} \textbf{42} (1982), 8--14.
\bibitem{HaSe} H. Harborth and M. Seemann, Snaky is a paving winner, \emph{Bull. Inst. Combin. Appl.} \textbf{19} (1997), 71--78.
\bibitem{IM} H. Ito and H. Miyagawa, Snaky is a winner with one handicap, \emph{HERMIS-$\mu\pi$} \textbf{10} (2009), 109--116.
\bibitem{Lipkinz} A. Lipkinz, \emph{snaky-14}, Lean 4 proof, December 2026, \url{https://github.com/pumpkinhe4d/snaky-14}.
\bibitem{OpenAI} OpenAI, Snaky in 21 Maker moves, preprint, 25 September 2026, \url{https://github.com/openai/math/blob/main/preprints/Snaky-in-21-Maker-moves-September-25-2026/article.pdf}.
\bibitem{Sieben} N. Sieben, Snaky is a 41-dimensional winner, \emph{Integers} \textbf{4} (2004), \#G5.
\bibitem{Zetters} T. G. L. Zetters, 8 (or more) in a row, \emph{Amer. Math. Monthly} \textbf{87} (1980), 575--576.
\end{thebibliography}
